\documentclass[11pt]{article}
\usepackage[letterpaper,margin=0.74in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Sharp orders for three-quarters circulant digraphs},pdfauthor={Sarvesh Kapre}}
\begin{document}
\begin{center}
{\LARGE\bfseries Sharp orders for three-quarters circulant digraphs\par}
\vspace{7pt}
Sarvesh Kapre \quad December 12, 2026
\end{center}

\noindent\textbf{Abstract.}\enspace
For every positive sector diameter \(k\), the maximum order of a three-quarters
circulant digraph is \(\lfloor(9k^2+22k+9)/8\rfloor\). This proves the conjecture
of Dalfó, Fiol, and Reyes for even \(k\), for which we verify their specified
generators, and gives the odd values as well. The upper bound also holds for
arbitrary finite abelian quotients of the sector ball.

For \(k\ge1\), let \(B_k=\{(x,y)\in\mathbb Z^2: |x|+|y|\le k,\ x\ge0\lor y\ge0\}\). In Conjecture 2.3 of Dalfó, Fiol, and Reyes \href{https://arxiv.org/abs/2609.33718}{[1]}, covering the cyclic group amounts to \(B_k+\Lambda=\mathbb Z^2\), where \(\Lambda\) is the kernel of the two-generator map. The following proof applies to any rank-two subgroup \(\Lambda\) with finite index \(m\).

The point \((-1,-1)\) has a representative in \(B_k\). Subtract the point from that representative, obtaining a nonzero vector in \(\Lambda\). If both coordinates of the representative are nonnegative, the vector has positive coordinates whose sum is at most \(k+2\). Otherwise it has opposite weak signs, and the sum of the coordinate magnitudes is at most \(k\). Interchange the coordinates or reverse the vector when necessary. Replace it by the primitive generator of the same line in \(\Lambda\), which preserves these bounds. There are therefore two cases for the chosen vector \(w\).

\section{Both coordinates positive}

Write \(w=(p,q)\), \(1\le p\le q\), \(p+q\le k+2\). Take \(P=(-(k-q+2),q-1)\). Every negative integer multiple added to \(P\) makes both coordinates negative. For \(j\ge0\), the second coordinate of \(P+jw\) is nonnegative, and its length is at least the second coordinate minus the first, namely \(k+1+j(q-p)>k\). Thus no translate of \(P\) by an integer multiple of \(w\) lies in \(B_k\).

Take a representative \(X\in B_k\) of \(P\). The lattice vector \(P-X\) is independent of \(w\), since every collinear lattice vector is an integer multiple of \(w\). The nonzero determinant is divisible by \(m\). Further, \(|\det(w,X)|\le qk\), since \(p\le q\). Therefore

\[
m\le|\det(w,P-X)|\le 2qk-q^2+2q+pq-p
\le -2q^2+(3k+5)q-k-2.
\]

The last step uses \(p\le k+2-q\) on the term \(p(q-1)\). Eight times the rightmost expression is
\[
9k^2+22k+9-(4q-3k-5)^2.
\]
This gives \(8m\le9k^2+22k+9\) for every \(k\). For even \(k\) the squared integer is odd and hence at least one, giving \(8m\le9k^2+22k+8\).

\section{Opposite weak signs}

Write \(w=(p,-q)\), \(p\ge q\ge0\), \(1\le t=p+q\le k\). Set \(h=\lfloor(2k+1)/t\rfloor\), \(x=\min(p-1,k-hq)\), and \(P=(x,x-k-1)\). Here \(hq\le k\) follows from \(2q\le t\) and \(ht\le2k+1\), so \(0\le x<p\).

For nonnegative \(j\), \(P+jw\) has nonnegative first coordinate and negative second coordinate. Its length is \(k+1+jt>k\). For \(j\ge1\), the first coordinate of \(P-jw\) is negative. If \(j\le h\), its second coordinate is also negative, since \(x\le k-hq\). If \(j>h\) and the second coordinate is nonnegative, the length is \(jt-(k+1)\ge k+1\), by the definition of \(h\). Thus this line also misses the ball.

Again the determinant with the representative difference is nonzero and divisible by \(m\). The bound \(|\det(w,X)|\le pk\) gives
\[
m\le 2pk+p-tx.
\]
If \(x=p-1\), this is at most \(t(2k-t)+2k\le k^2+2k\). If \(x=k-hq\), it is at most \(kt+t\le k^2+k\), using \(ht\le2k+1\). Both bounds imply the required order bound for every positive radius.

The upper bound uses coverage at radius \(k\), so it also applies when the smallest covering radius is less than \(k\).

\section{Matching constructions at all radii}

For any integer \(k\ge1\), set \(s=\lfloor k/4\rfloor\), \(t=k+2s+2\), \(q=k-s+1\), and \(m=tq-s-1\). Use steps \(1,-t\bmod m\). Replacing the second step by \(m-t\) gives a representative strictly between 1 and \(m\), since \(q\ge2\) and \(m-t\ge k+s+1\).

Write a residue representative \(0\le z<m\) as \(z=tj+\ell\) with \(0\le j<q\) and \(0\le\ell<t\). If \(\ell\le k-j\), the pair \((\ell,-j)\) lies in \(B_k\) and represents \(z\). Otherwise take \(x=\ell+s+1-t\), \(y=q-1-j\). Then \(y\ge0\), \(-s-j\le x\le s+j\), and \(x-ty=z-m\). This also lies in \(B_k\), so the group is covered.

The residue \(k\bmod m\) cannot be reached at radius \(k-1\). For any putative representative, \(|x-ty-k|\le t(k-1)+k<2m\), with the strict bound following from \(2m-t(k-1)-k=t(k-2s+2)>0\). Thus \(x-ty\) must equal one of \(k,k-m,k+m\). If it equals \(k\), then \(y\ge0\) forces \(x\ge k\), while \(y<0\) forces \(x<0\) and violates the sector condition. If \(x-ty=k-m\), the constraint \(|x|\le k-1\) forces \(y=q-1\) and \(x=-s-1\), of length \(k+1\). If \(x-ty=k+m\), the bound on \(x\) and the sector condition force \(y=-q\) and \(x=k-s-1\), of length \(2k-2s>k-1\). This proves exact radius \(k\).

The order satisfies

\[
9k^2+22k+9=8m+(k-4s-1)^2.
\]

The last square is at most four. Hence \(m=\lfloor(9k^2+22k+9)/8\rfloor\), matching the bound. For \(k=4s\) and \(k=4s+2\), \(m\) and \(m-t\) give exactly Dalfó, Fiol, and Reyes's proposed orders and steps. For \(k=4s+1\) and \(k=4s+3\), the maxima are respectively \(18s^2+20s+5\) and \(18s^2+38s+19\).

\section{Which pairs attain the maximum?}
Up to interchanging the steps and multiplying both by a unit modulo \(m\), every maximizing pair is \(1,-(k+2p)\). For \(k=4s,4s+1,4s+2\), the only choice is \(p=s+1\). For \(k=4s+3\), there are two inequivalent choices \(p=s+1\) and \(p=s+2\).

To see necessity, write \(k=4s+r\), \(0\le r\le3\). At maximum order, \(9k^2+22k+9-8m=(r-1)^2\). The cross-ray case is strictly below this order since \(m-(k^2+2k)=\lfloor(k+3)^2/8\rfloor>0\). In the positive-ray case the integer \(4q-3k-5\) belongs to a fixed residue class modulo four. Its smallest absolute value is \(|r-1|\). Equality in the upper bound therefore forces \(q=3s+1,3s+2,3s+3\) for \(r=0,1,2\), respectively, and \(q=3s+3\) or \(3s+4\) for \(r=3\). In particular \(q\ge2\). Equality in the multiplication by \(q-1\) now gives \(p=k+2-q\), with \(p<q\) in every positive-radius case.

The determinant inequality must also be tight. Since \(\det(w,P)>0\), it forces \(\det(w,X)=-qk\). With \(p<q\), the only point of the length ball that attains this value is \(X=(k,0)\). Then \(P-X=w-(k+2p,1)\) is a lattice vector. Both \(w\) and \(P-X\) belong to the kernel, so \((k+2p,1)\) does too. The second step is consequently \(-(k+2p)\) times the first step modulo \(m\), and the first step is a unit because the two steps generate the group.

Sufficiency follows from the construction with the parameter \(p-1\) in place of \(s\). The additional choice \(p=s+2\) at \(k=4s+3\) has \(q=3s+3\ge p\), \(t=k+2p\), and \(t(k-2(p-1)+2)>0\). These are the required bounds in the coverage and exact-radius arguments. Its order remains maximal because \(k-4(p-1)-1=-2\), whose square is the same as for the first choice. The two normalized second steps at these radii are distinct, and their product, using the negative representatives, is \((6s+5)(6s+7)=2m-k\). Since \(k+1<m\), their product is not \(1\) modulo \(m\), so unit rescaling and interchange cannot identify the two pairs.

\medskip
\noindent\textbf{Formal verification.}
Lean 4.33.1 checks both extremal conclusions. The equality classification above
is proved in writing.

\smallskip
\noindent\textbf{[1]} C. Dalfó, M. A. Fiol, and M. A. Reyes,
\emph{A note on three-quarters circulant digraphs}.
\href{https://arxiv.org/abs/2609.33718}{arXiv:2609.33718v1}, September 27, 2026.

\smallskip\noindent Related work by \href{https://github.com/the-omega-institute/trureturing/pull/11317}{the Omega Institute project} treats Conjecture 2.4 of the same paper. We study Conjecture 2.3. No priority claim is intended.

\par\medskip\noindent{\small\textbf{Proof files and authorship.}
\href{https://github.com/sarveshkapre/discoveries/tree/455bd8e7ad35d92e4be0a9a040e54573e6d30ee2/solves/three-sector-circulants}{Lean source at the proof revision}. Sarvesh Kapre directed the research and reviewed the full mathematical argument. OpenAI Codex developed the arguments, wrote the Lean proofs and drafted the manuscript. The text is licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.}
\end{document}